\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\spn}[1]{\langle #1\rangle}

\newcommand{\Ord}{\mathrm{Ord}}
\newcommand{\mvar}{\operatorname{mvar}}

\title[Mixed varieties and Weak Vop\v enka's Principle]{Mixed varieties of groups and\\ Weak Vop\v enka's Principle}
\author{Chris Ozols}
\date{December 27, 2026}

\begin{document}

\begin{abstract}
V.~S.~Anashin's Problem~10.2 in the Kourovka Notebook asks for a class of groups with three closure properties that is not a mixed variety. Such a class exists exactly when Weak Vop\v enka's Principle fails. Assuming the consistency of a supercompact cardinal, there are models of ZFC giving opposite answers even for classes definable with set parameters. The first statement has been checked in Lean~4 in terms of Semi-Weak Vop\v enka's Principle, taking one published theorem of Prze\'zdziecki as given. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

\noindent\textbf{Problem 10.2} (V.~S.~Anashin, Kourovka Notebook~\cite[p.~39]{Kou}).
\begin{quote}
A {\it mixed identity\/} of a group $G$ is, by
definition, an identity of an algebraic system obtained from $G$
by supplementing its signature by some set of 0-ary operations.
One can develop a theory of mixed varieties of groups on the basis
of this notion (see, for example, V.\,S.\,Anashin, {\it Math. USSR
Sbornik}, \textbf{57} (1987), 171--182). Construct an example of a
class of groups which is not a mixed variety, but which is closed
under taking factor-groups, Cartesian products, and those
subgroups of Cartesian powers that contain the diagonal subgroup.
\end{quote}
A \emph{mixed variety} is given by a set of constant symbols of any cardinality and a set of group words in these symbols and countably many variables. A group belongs if one assignment of the constants makes every word equal to $1$ for all values of the variables. We take groups up to isomorphism and products over sets, including the empty set.

\begin{theorem}\label{thm:main}
In G\"odel--Bernays set theory with choice for sets (GB~$+$~AC), a class as requested in Problem~10.2 exists if and only if Weak Vop\v enka's Principle (WVP) fails.
\end{theorem}

\begin{theorem}\label{thm:models}
Assume that ZFC with a supercompact cardinal is consistent. Then the existence assertion in Problem~10.2 is independent of GB~$+$~AC. In one model of ZFC a class definable with set parameters gives an example. In another, no such class does.
\end{theorem}

When WVP fails, there are graphs indexed by all ordinals with maps backward but none forward. We use Prze\'zdziecki's functor to turn them into an increasing chain of mixed varieties. We require certain elements to invert all commutators. Semidirect products separate the stages. Any set of groups in the union lies in one stage, so the union has all three closure properties. By Anashin's theorem a mixed variety has a single generator, which would put the whole union in one stage. Under WVP, Bagaria and Wilson's product reflection argument gives one generator for any class with the three closures. Wilson's results give the two models.

The Lean check assumes Prze\'zdziecki's 2014 theorem that his functor from graphs to abelian groups is almost full, and it includes no proof of Theorem~\ref{thm:models} or of the passage from Semi-Weak to Weak Vop\v enka's Principle.

\section{From groups to graphs}\label{sec:graphs}

A graph is a set with a binary relation. Write $X\to Y$ if some map of vertices from $X$ to $Y$ preserves edges. Semi-Weak Vop\v enka's Principle (SWVP) rules out a family $(X_\alpha)_{\alpha\in\Ord}$ indexed by all ordinals with
\begin{equation}\label{eq:graphs}
 X_\beta\to X_\alpha\quad\text{and}\quad X_\alpha\not\to X_\beta
 \qquad(\alpha<\beta).
\end{equation}
WVP rules out such families with a unique homomorphism $X_\beta\to X_\alpha$ for every $\alpha\le\beta$, including equality. Ad\'amek, Rosick\'y and Trnkov\'a introduced WVP, and Ad\'amek and Rosick\'y introduced SWVP. Wilson~\cite[Theorem~1.4]{Wil20} proved their equivalence in GB~$+$~AC.

Anashin~\cite[\S 2, Theorems~2.1 and~2.3]{Ana} proved that every mixed variety has the three closure properties and is generated by one member. For a group $P$, write $\mvar P$ for the mixed variety it generates. By definition, $H\in\mvar P$ exactly when some homomorphism $P\to H$ carries every mixed identity of $P$ to one on all of $H$ by mapping its coefficients. Anashin proved that $\mvar P$ consists precisely of the quotients of groups $S$ with $\Delta_I(P)\le S\le P^I$, where $\Delta_I(P)$ is the diagonal and $I$ is any set.

Nonexistence under WVP follows from known results. We adapt Bagaria and Wilson's product reflection argument~\cite[proof of Proposition~3.6 in the preprint]{BW} from definable to arbitrary classes. Give each group $P$ the relations
\[
 R_w^P(\bar p)\quad\Longleftrightarrow\quad w(\bar x,\bar p)=1
 \quad\text{for all }\bar x\in P^m,
\]
one for each $m\ge0$, $n\ge1$ and word $w$ in $m$ variables and $n$ coefficient symbols. We allow unused symbols. The word $y_1y_2y_3^{-1}$ in coefficient symbols alone encodes multiplication. Thus a homomorphism of these structures from $P$ to $H$ exists exactly when $H\in\mvar P$. The signature is countable and finitary, so by Hedrl\'in and Pultr the category of structures in this signature embeds fully into graphs~\cite[p.~3 of the preprint]{Wil22}.

Suppose $\mathcal K$ is a class as in Problem~10.2. Let $P_\gamma$ be the product of all groups in $\mathcal K\cap V_\gamma$, those of rank below $\gamma$. Then $P_\gamma\in\mathcal K$ and $\mvar P_\gamma\subsetneq\mathcal K$ since $\mathcal K$ has the three closures but is not a mixed variety. Starting at $0$, follow $\gamma$ by the least $\delta>\gamma$ with some $H\in\mathcal K\cap V_\delta$ outside $\mvar P_\gamma$, and take suprema at limits. Recursion on set-sized initial segments defines the sequence without choosing a class of witnesses $H$. For every later index $\eta$, the projections from $P_\eta$ onto $P_\gamma$ and $H$ preserve mixed identities since variable values lift. A structure map $P_\gamma\to P_\eta$ would therefore give one from $P_\gamma$ to $H$, a contradiction. The corresponding graphs satisfy~\eqref{eq:graphs}, so SWVP and hence WVP fail.

\section{From graphs to groups}\label{sec:stages}

We have found no earlier source for the construction in the other direction, from graphs to groups. For each nonempty graph $X$ we construct a mixed variety $\mathcal M_X$ and a group $H_X\in\mathcal M_X$ such that for nonempty $X,Y$,
\begin{equation}\label{eq:test}
 X\to Y\quad\Longleftrightarrow\quad
 \mathcal M_Y\subseteq\mathcal M_X\quad\Longleftrightarrow\quad H_Y\in\mathcal M_X.
\end{equation}

Prze\'zdziecki~\cite[Theorem~3.14]{Prz} constructed a functor $A$ from graphs to abelian groups that induces, for all graphs $X,Y$, the isomorphism
\begin{equation}\label{eq:functor}
 \Z[\Hom(X,Y)]\longrightarrow\Hom(A_X,A_Y),\qquad [g]\longmapsto A(g).
\end{equation}
Here $A_X=A(X)$ and the left side is free abelian on the graph homomorphisms. The functor is definable with set parameters. Fix its restriction to a set of representatives of countable graphs. For $X$ take the colimit over all maps from these representatives to $X$~\cite[Definition~3.1]{Prz}, a direct sum modulo the diagram relations. Postcomposition induces the maps.

\subsection*{An element for each vertex}
Let $B,T$ be the one-vertex graphs without and with a loop, respectively. For the unique $u\colon B\to T$, the map $r=A(u)$ generates the infinite cyclic group $\Hom(A_B,A_T)$ by~\eqref{eq:functor}. Choose $t\in A_B$ with $k=r(t)\notin\spn{2k}$. Indeed, otherwise every $a\in r(A_B)$ would satisfy $a=2ma$ for some integer $m$. Doubling on the image would be onto and have zero kernel. Composing $r$ with the inverse of doubling on its image would give a homomorphism $s$ with $2s=r$, impossible for a generator.

For a vertex $v$ of $X$, let $i_v\colon B\to X$ select $v$ and put $d_{X,v}=A(i_v)t$. Write $q_X\colon X\to T$ for the unique map. Since $gi_v=i_{g(v)}$ for every $g\colon X\to Y$ and $q_Xi_v=u$,
\[
 A(g)d_{X,v}=d_{Y,g(v)},\qquad A(q_X)d_{X,v}=k.
\]

\subsection*{The mixed identities}
Let $\mathcal M_X$ consist of the groups $L$ admitting a homomorphism $j\colon A_X\to L$ such that every $j(d_{X,v})$ conjugates each commutator in $L$ to its inverse. This is a mixed variety. With $[x,y]=xyx^{-1}y^{-1}$, impose on constants $y_a$ for $a\in A_X$ the equations
\[
 y_0=1,\qquad y_a y_{a'}=y_{a+a'},\qquad
 y_{d_{X,v}}[x_1,x_2]y_{d_{X,v}}^{-1}[x_1,x_2]=1
\]
for all $a,a'$ and $v$. The first two make $a\mapsto y_a$ a homomorphism. If $g\colon X\to Y$ and $j$ witnesses $L\in\mathcal M_Y$, then $j\circ A(g)$ witnesses $L\in\mathcal M_X$ since $A(g)d_{X,v}=d_{Y,g(v)}$. Thus $\mathcal M_Y\subseteq\mathcal M_X$.

\subsection*{The semidirect product}
To make the elements $d_{Y,v}$ act by inversion, take the additive group
\[
 N=\{b\colon A_T\to\Z:b(s+k)=-b(s)\text{ for all }s\in A_T\}.
\]
This subgroup of $\Z^{A_T}$ is torsion-free. To see it is nonzero, let $e$ be the indicator of $\spn{2k}$. Then $b(s)=e(s)-e(s+k)$ lies in $N$ since $e(s+2k)=e(s)$, and $b(0)=1$. Let $a\in A_Y$ act by $(a\cdot b)(s)=b(s+A(q_Y)a)$. Translations commute with translation by $k$, preserve addition and compose by adding their parameters, so this is an action by automorphisms. Since $A(q_Y)d_{Y,v}=k$, each $d_{Y,v}$ acts by negation.

Put $H_Y=N\rtimes A_Y$. All commutators lie in $N$ since $A_Y$ is abelian. Thus the inclusion of $A_Y$ witnesses $H_Y\in\mathcal M_Y$. If $X\not\to Y$, then $\Hom(A_X,A_Y)=0$ by~\eqref{eq:functor}. Every $j\colon A_X\to H_Y$ therefore has zero projection to $A_Y$, so its image lies in $N$ and centralizes $N$. For a vertex $v$ of $Y$ and $0\ne b\in N$, the commutator $[d_{Y,v},b]=d_{Y,v}\cdot b-b=-2b$ differs from its inverse by torsion-freeness. Since $X$ has a vertex $w$ and $j(d_{X,w})$ cannot invert this commutator, $H_Y\notin\mathcal M_X$. This proves~\eqref{eq:test}.

\subsection*{The union}
If SWVP fails, take a family as in~\eqref{eq:graphs}. No $X_\alpha$ is empty, since the empty graph maps to $X_{\alpha+1}$. By~\eqref{eq:test} the mixed varieties $\mathcal V_\alpha=\mathcal M_{X_\alpha}$ increase strictly, with $H_{X_\beta}\in\mathcal V_\beta\setminus\mathcal V_\alpha$ for $\alpha<\beta$. Put $\mathcal K=\bigcup_{\alpha\in\Ord}\mathcal V_\alpha$. Quotients and subgroups of powers containing the diagonal stay in the same stage. For a set-indexed family in $\mathcal K$, the least stage indices of its members form a set by replacement. The stage at their supremum contains all factors and thus their product, even for the empty family. If $\mathcal K$ were a mixed variety, Anashin's theorem would give $\mathcal K=\mvar P$ for some $P\in\mathcal V_\alpha$. Then $\mathcal K\subseteq\mathcal V_\alpha$, contradicting strict increase. This proves Theorem~\ref{thm:main}.

\section{Relative independence}

\begin{proof}[Proof of Theorem~\ref{thm:models}]
In a model of ZFC let $\kappa$ be supercompact and $\lambda$ the least strongly inaccessible cardinal. For $\theta=\kappa,\lambda$, inaccessibility gives $(V_\theta,\mathcal P(V_\theta))\models\mathrm{GB}+\mathrm{AC}$. Each set in $V_\theta$ has size below $\theta$, so regularity gives class replacement.

SWVP holds at $\kappa$ by Wilson~\cite[Proposition~1.1]{Wil20}. In $V_\lambda$ there is no strongly inaccessible cardinal, since $V_\lambda$ contains all subsets and functions needed to test inaccessibility below $\lambda$. Hence there is no measurable cardinal. Yet under SWVP, Wilson's characterization~\cite[Definitions~1.3--1.5 and Theorem~1.6 of the preprint]{Wil22} applied to the empty class gives a critical point of an elementary embedding of the universe into a transitive class, hence a measurable cardinal.

Restricting to classes definable with set parameters still gives GB~$+$~AC by substitution of definitions. SWVP persists at $\kappa$, and the absence of measurables still rules it out at $\lambda$. Thus with either choice of classes Theorem~\ref{thm:main} gives an example at $\lambda$ and none at $\kappa$. For a fixed formula $\varphi(G,p)$, the assertion that some set $p$ makes it define an example is first-order. It holds for some such formula at $\lambda$ and for none at $\kappa$, so at least one such sentence is independent of ZFC.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The Lean check assumes Prze\'zdziecki's 2014 theorem that his functor from graphs to abelian groups is almost full, and it includes no proof of Theorem~\ref{thm:models} or of the passage from Semi-Weak to Weak Vop\v enka's Principle.

Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}) checks at each universe $u$ that the existence assertion in Problem~10.2 is equivalent to failure of SWVP, assuming a functor preserving identities and composition with~\eqref{eq:functor} bijective for every pair of graphs. The only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The family in~\eqref{eq:graphs} is indexed by \texttt{Ordinal.\{u\}}. Groups, graphs, product index sets and coefficient alphabets are small in $u$. Classes need not be small. Closure under surjective images includes isomorphism invariance. Products include the empty product, and subgroups of powers must contain every diagonal element. One assignment of coefficients per group must work for all words and all variable assignments. Countably many variable names suffice since words are finite. The files are at \url{https://coldharvest.io/run/26}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems. GPT-6.2 Astra (OpenAI) wrote and criticized the proof in run 26 of ColdHarvest, a public record of AI attempts on open problems. The original proof is on the page of that run. The construction in Section~\ref{sec:stages} follows the variant with translation actions in the Lean formalization. GPT-6.3 Astra drafted the full version of this paper from those sources, and Claude Opus 5.6 (Anthropic) checked that draft. GPT-6.3 Astra also wrote this shorter version, directed by Claude Opus 5.6.

The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
Apart from the direction discussed in the introduction, we found no earlier answer to Problem 10.2 in searches through December 26, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

This is a shorter version of Part~5 of the collection \emph{Proposed answers to problems from the Kourovka Notebook} (\href{https://doi.org/10.5281/zenodo.25610632}{doi:10.5281/zenodo.25610632}).


\begin{thebibliography}{9}

\bibitem{Ana} V. S. Anashin, \emph{Mixed identities and mixed varieties of groups}, Math. USSR-Sb. \textbf{57} (1987), no.~1, 171--182. \href{https://doi.org/10.1070/SM1987v057n01ABEH003062}{doi:10.1070/SM1987v057n01ABEH003062}.

\bibitem{BW} J. Bagaria and T. M. Wilson, \emph{The weak Vop\v enka principle for definable classes of structures}, J. Symb. Log. \textbf{88} (2023), no.~1, 145--168. \href{https://doi.org/10.1017/jsl.2022.42}{doi:10.1017/jsl.2022.42}. \href{https://arxiv.org/abs/2012.11202v1}{arXiv:2012.11202v1}.

\bibitem{Kou} E. I. Khukhro and V. D. Mazurov (eds.), \emph{Unsolved Problems in Group Theory. The Kourovka Notebook}, No.~21, \href{https://arxiv.org/abs/1401.0300v52}{arXiv:1401.0300v52}, December 14, 2026.

\bibitem{Prz} A. J. Prze\'zdziecki, \emph{An almost full embedding of the category of graphs into the category of abelian groups}, Adv. Math. \textbf{257} (2014), 527--545. \href{https://doi.org/10.1016/j.aim.2014.02.027}{doi:10.1016/j.aim.2014.02.027}. \href{https://arxiv.org/abs/1104.5689v2}{arXiv:1104.5689v2}.

\bibitem{Wil20} T. M. Wilson, \emph{Weak Vop\v enka's Principle does not imply Vop\v enka's Principle}, Adv. Math. \textbf{363} (2020), Article 106986, 11~pp. \href{https://doi.org/10.1016/j.aim.2020.106986}{doi:10.1016/j.aim.2020.106986}. \href{https://arxiv.org/abs/1909.09333v1}{arXiv:1909.09333v1}.

\bibitem{Wil22} T. M. Wilson, \emph{The large cardinal strength of weak Vop\v enka's principle}, J. Math. Log. \textbf{22} (2022), no.~1, Article 2150024, 15~pp. \href{https://doi.org/10.1142/S0219061321500240}{doi:10.1142/S0219061321500240}. \href{https://arxiv.org/abs/1907.00284v2}{arXiv:1907.00284v2}.

\end{thebibliography}
\end{document}